\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={R-Equivalence and the Turing Jump on a Fixed Ninefold},
 pdfauthor={Sayed Barez},
 pdfsubject={Rational curves, arithmetic geometry and relative computability}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[proposition]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\Req}[1]{\mathrel{\sim_{R,#1}}}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Pic}{Pic}

\allowdisplaybreaks[2]
\title{$R$-Equivalence and the Turing Jump\\on a Fixed Ninefold}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct a smooth projective complete intersection $X$ of dimension nine over $\mathbb Q$, a rational point $Q$, and a computable sequence of rational points $P_e$. For every set $B$ of natural numbers, a multiquadratic extension $F_B$ makes the set of indices $e$ for which $P_e$ and $Q$ are $R$-equivalent over $F_B$ many-one equivalent to the Turing jump $B'$. Only the ground field varies. We characterize the relation on the marked pairs over every field of characteristic zero by finite sets of square conditions. The construction uses translations on an elliptic curve to keep integer computations unchanged under field extension. For every $e$, the points $P_e$ and $Q$ define the same class in the integral Chow group of zero-cycles on $X$ and lie on a smooth conic over every completion of $\mathbb Q$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $X$ be a projective variety over $\Q$ and let $F$ be a field of characteristic
zero. Two points of $X(F)$ are directly $R$-equivalent if they occur at two
$F$-rational parameters of a morphism $\PP^1_F\to X_F$. We write
$P\Req{F}Q$ for the equivalence relation generated by these pairs
\cite{manin}. Thus a witness is a finite chain, and every junction in the
chain is an $F$-point. A field extension can supply such a witness even
when both endpoints are rational over $\Q$.

How complicated can this dependence on the field be for one variety?
Write $\N=\{0,1,\ldots\}$ and let
$B'=\{n:\Phi_n^B(n)\text{ halts}\}$ be the jump of $B\subseteq\N$
in a fixed standard numbering of oracle machines.

\begin{theorem}[Uniform realization of the jump]\label{th:jump}
There exist a smooth geometrically integral projective complete intersection
$X/\Q$ of dimension nine, distinct points $Q,P_0,P_1,\ldots\in X(\Q)$
with $e\mapsto P_e$ computable, and a computable sequence of positive
squarefree integers $d_i$ with the following property. For every $B\subseteq\N$ put
\begin{equation}\label{eq:field}
 F_B=\Q\bigl(\sqrt{d_{2i+\chi_B(i)}}:i\in\N\bigr).
\end{equation}
Then, uniformly in $B$,
\begin{equation}\label{eq:jump}
 \{e:P_e\Req{F_B}Q\}\ \equiv_m\ B'.
\end{equation}
In the presentation of $F_B$ by square-root monomials, the full relation
on $X(F_B)$ also has Turing degree $\deg_T(B')$.
\end{theorem}

Here $\equiv_m$ denotes many-one equivalence. Both reductions in
\eqref{eq:jump} are computable without an oracle. In particular the same
list of rational coordinates serves for every level of the arithmetical
hierarchy. The equations of $X$ are fixed before $B$ is chosen.

\subsection{The field criterion}

Fix an acceptable numbering $(W_e)_{e\in\N}$ of the computably enumerable
families of finite subsets of $\N$. A program may print the same finite
set more than once. We distinguish an empty family from a family containing
the empty set. For $a\in\Q^\times$ the notation $a\in F^{\times 2}$ means
that $z^2=a$ has a solution in $F$. Define
\[
 S(F)=\{i:d_i\in F^{\times 2}\},\qquad
 D=\{13,17,221\}.
\]

\begin{theorem}[Field criterion]\label{th:criterion}
The data in Theorem~\ref{th:jump} can be chosen so that the classes of
$13,17,d_0,d_1,\ldots$ are independent in $\Q^\times/\Q^{\times 2}$.
For every field $F$ of characteristic zero and every $e$ one has
\begin{equation}\label{eq:criterion}
 P_e\Req{F}Q
 \quad\Longleftrightarrow\quad
 D\cap F^{\times 2}\ne\varnothing
 \quad\text{or}\quad
 (\exists A\in W_e)\ A\subseteq S(F).
\end{equation}
For every $e$ one has $[P_e]=[Q]$ in $\CH_0(X)$ with integral coefficients.
For each place $v$ of $\Q$, a smooth conic on $X_{\Q_v}$ contains $P_e$ and $Q$.

The canonical bundle of $X$ is very ample. The hyperplane class generates
$\Pic(X_{\overline{\Q}})\simeq\Z$, the geometric \'etale fundamental group is
trivial, and $\Br(X_{\overline{\Q}})=0$. For each number field $K$,
the natural map $\Br(K)\to\Br(X_K)$ is an isomorphism.
\end{theorem}

The second alternative in \eqref{eq:criterion} is a union of finite
conjunctions of square conditions. In particular it persists under
extension of the field, as a rational chain must. To recover negative
answers to oracle queries we use two square classes for each question.
Exactly one of them becomes a square in \eqref{eq:field}.

\begin{corollary}[One pair over quadratic fields]\label{cor:pair}
There is a single index $e_*$ such that
\[
 P_{e_*}\Req{\Q(\sqrt{d_i})} Q
 \quad\Longleftrightarrow\quad
 \Phi_i^\varnothing(i)\text{ halts}.
\]
All the quadratic fields in this assertion are real and pairwise distinct.
\end{corollary}

\subsection{Background and proof strategy}

Ganz \cite[\S\S2, 7--8]{ganz} constructs a fixed smooth projective variety
on which marked rational points realize a universal computably enumerable
equivalence relation. In the principal construction there the answers for
the marked points persist over every extension. A second construction
gives chains of four lines over every completion. Our question concerns
the information carried by the change of field itself. We prescribe the
dependence in \eqref{eq:criterion} even for infinite algebraic extensions.

We first deduce Theorem~\ref{th:jump} and Corollary~\ref{cor:pair} from
Theorem~\ref{th:criterion}. The geometric construction starts in
Section~\ref{sec:classes} with one double cover of an elliptic curve.
Its fibers at computable multiples of a point give independent square
tests. There are two difficulties in using these tests in a computation.
New division points appear over extensions, and a rational curve can
always be traversed backwards. Sections~\ref{sec:registers}
and~\ref{sec:program} handle these issues by translations and by retaining
the input throughout each unsuccessful computation.

In Section~\ref{sec:union} we realize the transitions by families of lines.
Six families of conics give the local assertion and a relation on
zero-cycles. Sections~\ref{sec:tangent} and~\ref{sec:ambient} place the
resulting union in a smooth complete intersection without introducing
any further rational curves. We use equations with moving coefficients
as in the method of Brotbek and Darondeau \cite[\S\S2--3]{bd}. The
coefficients here must vanish on the prescribed union. The tangent
estimate along this union determines the dimension nine.

\section{From square conditions to the jump}\label{sec:jump}

For $J\subseteq\N$ write $L_J=\Q(\sqrt{d_i}:i\in J)$. We work in a
fixed algebraic closure of $\Q$.

\begin{lemma}\label{lem:classes}
Under the independence hypothesis of Theorem~\ref{th:criterion},
$S(L_J)=J$ and $D\cap L_J^{\times 2}=\varnothing$ for every $J$.
\end{lemma}
\begin{proof}
For finite $I\subseteq J$, the monomials
$\prod_{i\in U}\sqrt{d_i}$, $U\subseteq I$, form a basis of $L_I$
over $\Q$ by elementary multiquadratic Galois theory. The independent
sign changes act on these basis vectors through distinct characters.
If $z\in L_I^\times$ has rational square, each sign change takes $z$
to $\pm z$. Hence $z$ is a rational multiple of a single basis vector.
The square classes that become trivial in $L_I$ therefore form exactly
the span of the $d_i$ for $i\in I$. Every element of $L_J$ belongs to a
finite such field. Independence, including the two classes of $13$ and
$17$, gives both conclusions since $221=13\cdot17$.
\end{proof}

It follows from \eqref{eq:criterion} that
\begin{equation}\label{eq:positive}
 \{e:P_e\Req{L_J}Q\}
  =\{e:(\exists A\in W_e)\ A\subseteq J\}.
\end{equation}
In particular any positive answer over $L_J$ already holds over a finite
subcompositum. Taking $W_{e_*}=\{\{i\}:i\in\varnothing'\}$ and $J=\{i\}$
proves Corollary~\ref{cor:pair}. Independence ensures that each $d_i>1$
and no two of the corresponding quadratic fields coincide.

\begin{proof}[Proof of Theorem~\ref{th:jump} assuming Theorem~\ref{th:criterion}]
Let $J_B=\{2i+\chi_B(i):i\in\N\}$. A finite partial function
$\sigma:\N\rightharpoonup\{0,1\}$ records a consistent list of answers
to oracle questions. Put
\[
 A_\sigma=\{2i+\sigma(i):i\in\operatorname{dom}\sigma\}.
\]
Then $A_\sigma\subseteq J_B$ if and only if $\sigma$ agrees with
$\chi_B$ throughout its domain.

Given $n$, dovetail all finite simulations of $\Phi_n(n)$ with finite
answer tables $\sigma$. A simulation that asks a question outside the
table supplies no output. Whenever a simulation halts using only its
table, print $A_\sigma$. This gives an index $g(n)$ effectively from $n$.
An actual halting computation asks only finitely many questions, and a
compatible halting simulation is a genuine computation with oracle $B$.
By \eqref{eq:positive},
\[
 n\in B'\quad\Longleftrightarrow\quad P_{g(n)}\Req{F_B}Q .
\]
In the opposite direction compile $e$ into the index of an oracle
machine that ignores its input, enumerates $W_e$, and halts as soon
as it finds a finite set contained in $J_B$. Each containment test
takes finitely many queries to $B$. The compiler is independent of $B$.
This proves \eqref{eq:jump}.

For the full relation put $r_i=\sqrt{d_{2i+\chi_B(i)}}$. Code a field
element by the finitely supported list of its rational coefficients
in the basis $r_U=\prod_{i\in U}r_i$ indexed by finite subsets $U$
of $\N$. Equality and addition use the lists alone. Multiplication uses
\[
 r_Ur_V=r_{U\mathbin{\triangle}V}
             \prod_{i\in U\cap V} d_{2i+\chi_B(i)} .
\]
Inversion is linear algebra in a finite subfield. Thus the presentation
is computable relative to $B$. Conversely the square of the distinguished
basis element $r_{\{i\}}$ recovers $\chi_B(i)$ from its rational coefficient.
A rational number always uses just the empty-set coordinate.

Normalize projective coordinates at the first nonzero entry. With oracle
$B$, enumerate all finite lists of tuples of homogeneous binary forms,
each tuple having a common degree. Check that each tuple has no common
geometric zero on $\PP^1$ by a polynomial gcd on the affine chart and a
test at infinity. Substitution checks the equations of $X$. Check the
endpoints and junctions at $0$ and $\infty$, which suffice after independent
changes of parameter on the nonconstant links. Include equality as a
chain of length zero. This enumerates the full relation relative to $B$.
The marked pairs have computable codes independent of $B$, so the lower
bound already proved applies to the full relation as well.
\end{proof}

\section{Independent tests from one double cover}\label{sec:classes}

Consider the elliptic curve and rational point
\[
 E:\quad \eta^2=\xi^3-2,\qquad T=(3,5),\qquad O=[0:1:0].
\]
We write the group law additively. The point $T$ has infinite order by
Nagell--Lutz \cite[Chap.~II]{st}, since its nonzero ordinate has square
$25$ and $25$ does not divide the discriminant $-1728$.
Put $f=\xi^2+1$ on $E$ and let $\pi:C\to E$ be the normalization of $E$
in the extension obtained by adjoining $\sqrt f$.

\begin{lemma}\label{lem:independent}
The map $\pi$ is a finite flat double cover, and $C$ is a smooth
geometrically integral projective curve of genus three. There are
computable integers $1\le j_0<j_1<\cdots$ and positive squarefree
integers $d_i$ satisfying the independence assertion of
Theorem~\ref{th:criterion} such that, over every characteristic-zero field,
\begin{equation}\label{eq:lift}
 \pi^{-1}(j_iT)(F)\ne\varnothing
       \quad\Longleftrightarrow\quad d_i\in F^{\times 2}.
\end{equation}
\end{lemma}
\begin{proof}
Above each root of $\xi^2+1$ the coordinate $\eta$ is nonzero. The four
geometric zeros of $f$ are simple and the unique pole at $O$ has order
four. In particular $f$ is not a geometric square. Normalization gives
a smooth projective curve, and the finite map is flat since the base
is a smooth curve and the direct image is torsion free. The four simple
branch points give $2g(C)-2=4$ by Riemann--Hurwitz.

The values $f(jT)$ for $j\ge1$ are positive finite rationals. If their
square classes were finite in number, choose representatives $a$ of
those classes. The smooth projective models of
\[
                         a z^2=f
\]
would be finitely many curves of genus three over $\Q$ whose rational
points project onto all the distinct $jT$. This contradicts Faltings's
finiteness theorem \cite{faltings}.

Start with the span of $13$ and $17$ in the $\Ftwo$-vector space
$\Q^\times/\Q^{\times 2}$. Scan $j=1,2,\ldots$, retaining $j$ whenever
the class of $f(jT)$ lies outside the current span, and then enlarge the
span by this class. Every finite span is finite, so the search for each
successive $j_i$ terminates. The group law, the square tests against the
finite span, and extraction of the positive squarefree representative
$d_i$ are effective over $\Q$. None of these operations requires an
effective bound for rational points. The fiber at $j_iT$ has equation
$z^2=f(j_iT)$, which proves \eqref{eq:lift}.
\end{proof}

\begin{example}
The first test has $j_0=1$ and $d_0=10$. An enumerator printing just
$\{0\}$ will give a pair connected over $\Q(\sqrt{10})$ and disconnected
over $\Q$. An enumerator printing $\varnothing$ gives a connected pair
already over $\Q$. One that prints nothing gives a disconnected pair
over $\Q$, regardless of how many stages it runs.
\end{example}

\section{Integer operations by elliptic translations}\label{sec:registers}

A state is a projective variety over $\Q$ with a name from a finite list.
For each $F$ its labels are its $F$-points. A closed correspondence
$H\subset V\times W$ gives an undirected edge from $(V,a)$ to $(W,b)$
for each $(a,b)\in H(F)$. The states used below are products of copies
of $E$ and $C$, together with point states. Distinct copies of the same
variety are distinct states. Section~\ref{sec:union} realizes the edges
by lines.

An ordinary machine state is a copy of $E^2$. Fix distinct primes
$p_1=2,p_2=3,p_3,\ldots,p_h$ for a finite list of counters. The labels
representing machine configurations have the form
\begin{equation}\label{eq:label}
 (x,y)=\left(\left(\prod_{\nu=1}^h p_\nu^{c_\nu}\right)T,\ kT\right),
 \qquad c_\nu\in\N,\quad k\in\Z .
\end{equation}
Unique factorization and the infinite order of $T$ recover every counter.
We call these labels represented. The curve $E(F)$ can also contain
arbitrary division points of $T$ and nonzero torsion. In particular the
graph of the isogeny $[p]$ would give spurious inverse transitions.

\subsection{Multiplication and division}

For each use of a prime $p$, introduce a separate state $E^3$ with no
external attachments except the two embeddings
\begin{equation}\label{eq:sides}
 (x,y)\longmapsto(x,O,y),\qquad
 (x',y)\longmapsto(O,x',y).
\end{equation}
Its internal edges are given by the graph of the translation
\begin{equation}\label{eq:translate}
                 (u,v,y)\longmapsto(u-T,v+pT,y).
\end{equation}

\begin{lemma}\label{lem:translate}
Over every $F$ the relation between the two sides of \eqref{eq:sides}
through this state consists exactly of
\[
           (\ell T,y)\longleftrightarrow(p\ell T,y),
                 \qquad \ell\in\Z,\quad y\in E(F).
\]
Any path through the state returning to the same side preserves its label.
\end{lemma}
\begin{proof}
The full orbit from $(x,O,y)$ consists of the points
$(x-\ell T,\ell pT,y)$ for $\ell\in\Z$. It meets the other side
precisely when $x=\ell T$, and the output is forced. Two meetings with
the same side would differ by a multiple of $T$ or of $pT$ equal to
$O$. In either case the difference in step counts is zero.
\end{proof}

On represented labels the forward passage increments the exponent of
$p$. The reverse passage decrements it and exists precisely when the
exponent is positive. The relevant integer is the signed number of
translations in a finite path. Extension of the ground field cannot
change that integer condition.

\subsection{A zero test}

Fix $1\le a<p$. Use two copies of $E^3$ with the same translation
\[
                    (u,v,y)\longmapsto(u-pT,v+T,y).
\]
Attach the first copy at $(x,O,y)$ and the second at $(x',O,y)$.
Connect the copies by the identity on the closed locus $u=aT$ alone.
Starting at the first attachment, the label after $\ell$ steps is
$(x-\ell pT,\ell T,y)$. Consequently a crossing is possible precisely
when $x=(a+\ell p)T$ for some $\ell\in\Z$. The quantity $u+pv$ is
invariant under translations and crossings, so any exit at $v=O$
recovers $x'=x$. Conversely reversing the translations in the second
copy gives this exit whenever a crossing is possible.

Taking separate copies for the $p-1$ nonzero residues gives the identity
on the integer multiples of $T$ with coefficient prime to $p$. For the
encoding \eqref{eq:label} this is exactly the zero branch for the
$p$-counter. Together with Lemma~\ref{lem:translate} it realizes a
decrement with a conditional jump on zero. At every represented label
exactly one of the two branches applies.

\subsection{Testing the field}

Translation of $y$ by $\pm T$, unrestricted identities, and the
identity on $y=O$ are closed correspondences. To test whether $y$ lifts
to $C$, use the two graphs
\begin{equation}\label{eq:query}
 E^2 \ \xleftarrow{\ \mathrm{id}\times\pi\ }\ E\times C\
       \xrightarrow{\ \mathrm{id}\times\pi\ }\ E^2 .
\end{equation}
The middle copy has only these attachments. A path between the outside
states exists at $(x,y)$ exactly when some $z\in C(F)$ satisfies
$\pi(z)=y$. Every exit has the same label $(x,y)$. In particular,
when $y=j_iT$ this is the test $i\in S(F)$.

For each instruction we can now replace paths through its auxiliary
states by the resulting relation on the outside states. Indeed every
excursion that returns to its starting side fixes the label, and every
move in the resulting relation has a realizing path. Different
instructions use disjoint auxiliary states. In this reduced graph every
edge between ordinary states with one represented endpoint has both
endpoints represented. For division this uses the exact description in
Lemma~\ref{lem:translate} and unique factorization. This two-sided
property will be used when following paths backwards.

\section{A computation with undirected edges}\label{sec:program}

Use a distinguished input state $E$ and mark its points
\begin{equation}\label{eq:points}
                         P_e=2^{e+1}T .
\end{equation}
Join $x\in E$ to $(x,O)$ in a state $U=E^2$. At $U$ allow the increment
of the $3$-counter as a loop, traversable in both directions. Before
attaching any verification states, the labels of $U$ reachable from
$P_e$ are exactly
\begin{equation}\label{eq:starts}
                     (2^{e+1}3^m T,O),\qquad m\in\N .
\end{equation}
Indeed the reverse move stops at $m=0$. These sets for different $e$
are disjoint and all avoid $(O,O)$.

\subsection{The verifier}

Join $U$ by the identity to the entry of a fixed deterministic program.
For the moment retain a direction on the program instructions after
replacing the auxiliary states as above. Number printing stages from zero,
with at most one completed output per stage. We implement the following
program.

\begin{enumerate}
\item Check $y=O$, check that every counter except the first two is
zero, and require a positive first counter. The last check can be made
by a decrement followed by an increment, with no zero exit.
A failed check stops in its current configuration.
\item Copy each of the first two counts, in order, to a permanent
counter and a working counter. Each iteration decrements the source,
increments the permanent counter and then increments the working
counter. Use a separate control state after each instruction.
\item On the working input $(e+1,m)$ simulate the enumerator of $W_e$
through stage $m$. Stop unsuccessfully if it prints no completed set at
that stage. Otherwise let $A$ be the set printed there.
\item For each $i\in A$ in increasing order, compute $j_i$ by
Lemma~\ref{lem:independent}. Starting with $y=O$, translate by $T$
exactly $j_i$ times, and take the transition \eqref{eq:query}. If the
transition is unavailable, there is no successor. After crossing, use a
saved count to return $y$ to $O$ by translations by $-T$.
\item After all tests succeed, clear the counters, including the two
permanent ones, by tested decrements. Stop at the single label $(T,O)$
in the final state. The empty set leads directly to this clearing stage.
\end{enumerate}

A finite number of counters suffices for this program
\cite[Chaps.~11, 14]{minsky}. For completeness, two stacks encode the
tape on the two sides of a Turing machine head, with the current symbol
in finite control. Represent a stack by an integer in a fixed base $b$
with digits in $\{1,\ldots,b-1\}$ and the top digit least significant.
Pushing $a$ replaces $n$ by $bn+a$, and popping takes quotient and
remainder by $b$. Transfer loops with a scratch counter implement
multiplication by $b$. Repeated unit decrements, counting modulo $b$
in finite control, implement division with remainder. Zero denotes the
empty stack. This simulates a fixed universal machine and the arithmetic
of Lemma~\ref{lem:independent}. Thus the number of primes, control states
and correspondences is independent of $e,m$ and $F$.

\subsection{Why reverse paths preserve rejection}

\begin{lemma}\label{lem:partial}
Let $f$ be a partial function on a set. Two vertices in the same
undirected component of its graph have intersecting forward trajectories,
where the trajectory includes its starting vertex. In particular the
property of reaching a given terminal vertex is constant on a component.
\end{lemma}
\begin{proof}
Adjacent vertices have intersecting trajectories. If two trajectories
meet a third one, compare their meeting times on the third trajectory.
The later meeting point belongs to all three, since successors are
unique. This proves transitivity and hence the first assertion. A
trajectory meeting one that ends at a terminal vertex has the same end.
\end{proof}

\begin{proposition}\label{prop:verify}
Attach a point $Q$ both to $O$ on the input state and to $(T,O)$ in the
final state. In the resulting undirected graph, $P_e$ is connected to
$Q$ precisely when some $A\in W_e$ satisfies $A\subseteq S(F)$.
\end{proposition}
\begin{proof}
A witnessing set is printed at a finite stage $m$. Follow
\eqref{eq:starts} to this $m$, run the program forward and use the
final attachment. Each query succeeds by \eqref{eq:lift}.

For the converse remove $Q$ and temporarily remove the edges from $U$
to the verifier. On represented labels the reduced verifier is the
graph of a partial function. The branch conditions are disjoint and
each successful query has a unique outside output. By
Lemma~\ref{lem:partial}, a rejected start cannot reach the final label
even along an undirected path.

We must also exclude travel between different starts through a component
that never reaches the final label. Until the clearing stage, the initial
pair of counts can be recovered along every valid forward computation.
During the preliminary tests the counts are unchanged except for the
one temporary decrement in the positivity test. During copying, each
original count is the sum of its remaining source and permanent counts,
plus one precisely between its decrement and the corresponding permanent
increment. The control state specifies this correction. Thereafter the
permanent counts remain unchanged. A rejected trajectory never enters
the clearing stage. Hence intersecting rejected trajectories of valid
starts have identical initial pairs. There is no common rejection vertex
at which this information is lost.

An invalid represented start fails in the initial checks and cannot
intersect a valid trajectory there. The checks use separate control
states, preserve the data being tested, and are never reentered. A
nonrepresented start cannot enter a represented component by the
two-sided property proved in Section~\ref{sec:registers}. Applying
Lemma~\ref{lem:partial} again, every excursion into the verifier from
a rejected label in \eqref{eq:starts} returns, if at all, to that same
label of $U$.

If every $m$ fails, reinstating the entry edges therefore leaves the
reachable labels in $U$ exactly as in \eqref{eq:starts}. Neither the
origin of the input state nor the final label is reachable. These are
the only two neighbors of $Q$, proving the converse.
\end{proof}

\section{Realization by lines and conics}\label{sec:union}

\subsection{Lines for the transitions}

We first arrange that no two transitions use the same unordered pair
of states and that each state has at most three incident transitions.
For a correspondence $H$ from $V$ to $W$, insert two new copies of
$H$ and replace the edge by
\[
          V\longleftarrow H_1
          \xrightarrow{\ \simeq\ } H_2\longrightarrow W .
\]
The outside maps are the two projections. This also works for loops
and parallel edges. Each correspondence above is a graph of a map
on a closed domain, so its parameter space is a product of the stated
curves or a point. The projections are closed embeddings except for
the degree-two maps in \eqref{eq:query}. An excursion from one end back
to that end preserves its label. Insert these subdivisions wherever
needed, leaving the simple attachments of the distinguished input and
of $Q$ unsubdivided. At the final label use a separate point state
joined to that label and to $Q$.

Replace a state with many incidences by a path of copies of itself
joined by identities, assigning at most one original incidence to each
copy. Do this also at every target of a degree-two map. In particular
each such target has at most one degree-two incidence and at most two
other incidences. These changes preserve connectivity between the
original labels over every $F$. The distinguished input still has only
its attachment to $U$ and the line from $O$ to $Q$. The point $Q$ has
just two ordinary attachments.

Embed each state in a separate projective coordinate block. Use the
plane cubic followed by the second Veronese embedding for the
distinguished input. For each correspondence $H\subset V\times W$
take the union of the lines between its paired endpoints. It is the
image of the projective bundle of the direct sum of the two
tautological lines over $H$ and hence is closed. Let $Z_0$ be the
reduced union of the states and all these line families.

\begin{lemma}\label{lem:lines}
Over every $F$, two state points in $Z_0(F)$ are $R$-equivalent on
$Z_0$ if and only if their labels lie in the same component of the
undirected graph over $F$.
\end{lemma}
\begin{proof}
Each edge supplies a line defined over $F$. In the other direction,
a morphism from $\PP^1_F$ to a state is constant, as follows by
projection to the curve factors and Riemann--Hurwitz. The image of a
nonconstant morphism to $Z_0$ must therefore have generic point in a
line family off its two endpoint blocks. Projecting to these blocks
gives two rational maps to proper states. They extend to $\PP^1_F$
and are constant, with values in $F$ because the parameter line has
$F$-points. The values belong to the correspondence, and the image
is contained in their joining line.

The two nonzero blocks of an interior point identify its family,
and projecting to them identifies the line. Thus two different lines
can meet only in endpoint blocks. Removing repeated links on the same
line, a chain changes lines only at rational state points. In particular
passage through \eqref{eq:query} requires an actual $F$-point of the
middle state, even if the two geometric lifts of $y$ are conjugate.
\end{proof}

\subsection{Conics for the local condition}

Write $[v]\in E\subset\PP^2$ for a plane cubic point and identify
$v^2$ with the symmetric matrix $vv^{\mathsf t}$. Write the coordinates
of the input block as $L$ and the scalar coordinate of $Q$ as $w$.
Adjoin two three-dimensional coordinate blocks $M_1,M_2$, shared by
all six families below and zero on $Z_0$. For each
$\lambda\in\{\pm\sqrt{13},\pm\sqrt{17},\pm\sqrt{221}\}$ take the image
\begin{equation}\label{eq:conic}
 [L,w,M_1,M_2]=
 [s^2 vv^{\mathsf t},\ t^2,\ stv,\ \lambda stv],
             \qquad [v]\in E .
\end{equation}
All unlisted blocks vanish. Here $(sv,t)$ is a nonzero vector in the
sum of the tautological line over $[v]$ and a trivial line, taken up
to scaling. This projective bundle description proves closedness.
For fixed $[v]$ the three coefficient vectors of $s^2,st,t^2$ are
linearly independent, giving a smooth plane conic from $[v^2]$ to $Q$.
The six images together are Galois invariant. Let $Z$ be their reduced
union with $Z_0$, defined over $\Q$.

\begin{proposition}\label{prop:union}
The marked pairs on $Z$ satisfy \eqref{eq:criterion}. They lie on smooth
conics over every completion of $\Q$, and $[P_e]=[Q]$ in $\CH_0(Z)$.
\end{proposition}
\begin{proof}
If $D\cap F^{\times 2}\ne\varnothing$, one of \eqref{eq:conic} gives
the required conic for every input. Otherwise there is no $F$-point
on these families with $M_1\ne0$, since the ratio of corresponding
entries of $M_2$ and $M_1$ would recover $\lambda$. When $M_1=0$ the
point lies on the input or is $Q$. Thus $Z(F)=Z_0(F)$ in this case.
Since $\PP^1(F)$ is dense in $\PP^1_F$, every $F$-morphism from the
line to $Z$ then factors through $Z_0$. Lemma~\ref{lem:lines} and
Proposition~\ref{prop:verify} prove the criterion.

For an odd prime $\ell$ away from $13$ and $17$, the two numbers are
units. If both are nonsquares in $\Q_\ell$, their product is a square
because there are two unit square classes. At $13$ use $17\equiv 2^2$
modulo $13$, and at $17$ use $13\equiv 8^2$ modulo $17$. These roots
lift by Hensel's lemma. At $2$ use $17\equiv1\bmod 8$, and at the
real place all three are squares. The conics also persist over every
completion of any number field.

Finally let $R$ be any rational point of the input $E$. Over
$\Q(\sqrt{13})$ the conic through $R$ and $Q$ identifies their
zero-cycle classes. Proper pushforward to $Z$ gives
\begin{equation}\label{eq:twice}
                    2([R]-[Q])=0\quad\text{in }\CH_0(Z).
\end{equation}
The line from $O$ to $Q$ gives $[O]=[Q]$. On $E$ the map
$R\mapsto [R]-[O]$ identifies the elliptic group law with addition of
degree-zero divisor classes. With $R_e=2^eT$ we have $P_e=2R_e$
in that law. Pushing forward from $E$ to $Z$ gives
\[
 [P_e]-[Q]=[P_e]-[O]=2([R_e]-[O])=2([R_e]-[Q])=0
\]
by \eqref{eq:twice}. This is an integral equality.
\end{proof}

\section{Tangent spaces of the prescribed union}\label{sec:tangent}

All dimensions in this section are geometric. For a point $z\in Z$,
let $t(z)=\dim T_zZ$ denote the dimension of the Zariski tangent
space of the reduced union in its ambient projective space.

\begin{proposition}\label{prop:bound}
There is a finite stratification of $Z_{\overline{\Q}}$ by locally
closed sets $S$ such that
\begin{equation}\label{eq:bound}
                    \dim S+t(z)\le 9\qquad(z\in S).
\end{equation}
\end{proposition}

\begin{proof}
The bounds are summarized below. In the third row $a$ is the dimension
of a state without an incident degree-two projection onto it. We count
the distinguished input and $Q$ separately.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Locus & $\dim S$ at most & $t(z)$ at most & Sum at most\\
\midrule
Line interiors & $4$ & $4$ & $8$\\
Conic interiors & $2$ & $2$ & $4$\\
Ordinary state of dimension $a\le3$ & $a$ & $a+3$ & $9$\\
Target of a double cover & $2$ & $6$ & $8$\\
Distinguished input & $1$ & $5$ & $6$\\
Point $Q$ & $0$ & $8$ & $8$\\
\bottomrule
\end{tabular}
\end{center}

Off the state blocks, the two projections of a line family recover
its parameter in $H$. Trivializing the two endpoint lines recovers
a nonzero relative scalar, so this open part is smooth of dimension
$\dim H+1\le4$. For \eqref{eq:conic} off the endpoints, set $w=1$.
The vector $M_1$ is a nonzero vector on the tautological line above
$[v]=[M_1]$, and it determines $L$ and $M_2$ for fixed $\lambda$.
Each such open part is smooth of dimension two. All these interiors
are disjoint.

At a state $V$ of dimension $a$, project to its own coordinate block on
an affine chart meeting $V$. This projection takes the union locally
into $V$, so that block contributes at most $a$ directions. To bound
the other blocks we give equations vanishing on the entire reduced
union near the point. This matters because separate tangent bounds
on irreducible components need not bound the tangent of their union.

For an attachment whose projection to $V$ is a closed embedding,
the other endpoint varies as a line subbundle in the other coordinate
block over the closed attachment locus. Choose a local basis of equations
annihilating this line, and lift the coefficients from that locus to
$V$. Applied to the other block, the resulting linear forms vanish on
the attachment. They also vanish on all other incident families since
that block is zero there. At the state the differentials constrain the
other block to at most one direction. Off the attachment locus the
other block vanishes locally. This proves the estimate $a+3$ for
ordinary states.

For a query with degree-two projection $q:H\to V$, write $\mathcal L$
for the very ample line bundle of the opposite embedded endpoint on
$H$, which is a copy of $E\times C$. If the coordinate block there is
the vector space $W$, restriction gives a surjection
\[
             W^\vee\otimes\OO_V\longrightarrow q_*\mathcal L .
\]
Indeed $q$ is finite flat of degree two, so the target is locally free
of rank two. The embedding separates every length-two fiber, including
a nonreduced fiber at ramification. Fiberwise surjectivity gives the
asserted surjection. Its dual is a rank-two subbundle of $W\otimes\OO_V$
containing the opposite endpoint vectors. The preceding equations now
leave at most two directions for this attachment. The state contributes
two and the other two incidences contribute at most one each.

At the distinguished input the columns of $L$ span the line $[v]$.
Each of $M_1,M_2$ is proportional to any locally nonzero column, a
condition holding on the ordinary attachments as well. These blocks
therefore contribute at most two directions in total. The scalar $w$
and the enumerating attachment contribute at most one each, in addition
to the tangent of $E$.

At $Q$ work on $w=1$ and let $L_O$ be a fixed vector representing the
Veronese image of $O$. The entire union on this chart satisfies
\[
                   L-M_1M_1^{\mathsf t}\in\langle L_O\rangle .
\]
This follows from \eqref{eq:conic} and from the two ordinary lines
through $Q$. Linearization leaves one direction for $L$, six for the
mixed blocks, and one for the line to the terminal point. This proves
the last bound. Refining the indicated loci by tangent dimension gives
the claimed finite stratification.
\end{proof}

\section{A smooth complete intersection containing the union}\label{sec:ambient}

We now give the construction that prevents extra rational curves.
We work geometrically for the incidence estimates and keep track of
the field of definition of the resulting equations.

\begin{proposition}\label{prop:ambient}
Let $Z\subset\PP^N_{\Q}$ be a reduced projective subscheme satisfying
\eqref{eq:bound}, with $N\ge40$. There is a smooth geometrically integral
complete intersection $X/\Q$ of dimension nine containing $Z$, with
very ample canonical bundle, such that every nonconstant morphism
$\PP^1\to X$ over any characteristic-zero extension has image in $Z$.
\end{proposition}

\begin{proof}
Put $c=N-9$. Take $d$ strictly larger than the degrees of a finite set
of homogeneous generators of the ideal of $Z$, and an integer
$r>2(d+1)N$. Let $\mathcal A$ be the affine space of arrays
$(a_{ij})$ of independent elements of $H^0(\PP^N,\II_Z(d))$ for
$1\le i\le c$ and $0\le j\le N$. Define $X$ by the equations
\begin{equation}\label{eq:equations}
                G_i=\sum_{j=0}^N a_{ij}(x)x_j^{r+1}=0,
                      \qquad 1\le i\le c .
\end{equation}

\medskip
\noindent\emph{Smoothness along and away from $Z$.}
At $z\in Z$ the sections of $\II_Z(d)$ generate the twisted ideal
and hence their differentials span the annihilator of $T_zZ$.
At least one $x_j$ is nonzero. Thus each $dG_i$ ranges independently
over this conormal image of dimension $N-t(z)$. The determinantal
condition of rank less than $c$ has codimension
\[
                   N-t(z)-c+1=10-t(z).
\]
This exceeds the dimension of the stratum containing $z$ by
\eqref{eq:bound}. Stratifying by $t(z)$ and projecting the incidences
to $\mathcal A$ excludes only a subset of smaller dimension.

At $x\notin Z$ some homogeneous generator of the ideal is nonzero at
$x$. Its products with all forms of the complementary positive degree
give arbitrary first jets there. Hence the first jets of the $a_{ij}$
are independently arbitrary, as are those of the $G_i$ by using one
nonzero coordinate. Vanishing of all $G_i$ followed by failure of
differential rank costs $c+(N-c+1)=N+1$ conditions. Thus a general
choice is smooth of dimension nine everywhere. A positive-dimensional
projective complete intersection is geometrically connected, and
smoothness then gives geometric integrality.

\medskip
\noindent\emph{Ranks in tangent directions.}
Fix $x\notin Z$ with support $J=\{j:x_j\ne0\}$ of size $s+1$ and
a projective tangent direction $[v]\in\PP(T_x\PP^N)$. Choose a local
affine frame for homogeneous coordinates and use $v_j$ for the
directional derivative of $x_j$. For $j\in J$ put
\begin{equation}\label{eq:rows}
 \begin{aligned}
 w&=(x_j^r)_{j\in J},&
 \alpha_{ij}&=x_ja_{ij},&
 \theta_{ij}&=x_j\,da_{ij}(v)+(r+1)a_{ij}v_j .
 \end{aligned}
\end{equation}
The equations $G_i(x)=dG_i(v)=0$ say exactly that
$\alpha_i\cdot w=\theta_i\cdot w=0$. Terms outside $J$ contribute
nothing even to the derivative. Before imposing these conditions each
pair of rows is arbitrary, by the first-jet calculation and $x_j\ne0$
on $J$. After the $2c$ independent conditions the rows vary freely in
$w^\perp$, which has dimension $s$.

There are at most $s+N-1$ parameters for $(x,[v])$.
For $s=0$ the $2c$ conditions alone exclude such pairs for general
coefficients. For $s\ge1$ the locus where a specified pair
$\alpha_i,\theta_i$ is dependent has additional codimension $s-1$.
The locus where the full collection of $2c$ rows fails to span
$w^\perp$ has additional codimension $2c-s+1$. The corresponding
incidence dimensions minus $\dim\mathcal A$ are bounded by
\begin{align*}
 s+N-1-2c-(s-1)&=N-2c<0,\\
 s+N-1-2c-(2c-s+1)&\le 3N-2-4c<0 .
\end{align*}
There are finitely many supports, charts and row pairs. Removing the
closures of all bad projections, including those for smoothness,
leaves a nonempty open in $\mathcal A$ defined over $\Q$. It has a
rational point because $\Q$ is infinite. If equations are desired
algorithmically, the incidences are given by finite polynomial
conditions, and elimination followed by enumeration of rational
arrays selects such a point. Fix this choice once and for all.

\medskip
\noindent\emph{Exclusion of additional rational curves.}
Suppose a nonconstant morphism $g:\PP^1\to X$ has image meeting the
complement of $Z$. Use its generic coordinate support $J$ and write
$H=g^*\OO_{\PP^N}(1)$. Then $\deg H>0$. At a general point the
differential of $g$ is nonzero by characteristic zero. The row
conditions just proved therefore apply in its tangent direction.

On the parameter line use the pulled-back coordinates and coefficients
in a local frame of $H$. Write $\alpha_i$ as in \eqref{eq:rows} and
write $\theta_i$ with entries $x_j\,da_{ij}+(r+1)a_{ij}\,dx_j$,
now using differentials on the line. For every $i$ and $j\in J$ the row
\begin{equation}\label{eq:omega}
               \omega_{ij}=\alpha_{ij}\theta_i-\theta_{ij}\alpha_i
\end{equation}
has entries in $\Omega^1_{\PP^1}\otimes H^{2(d+1)}$. Indeed rescaling
local coordinates by a unit $u$ multiplies $\alpha_i$ by $u^{d+1}$
and changes $\theta_i$ to
\[
        u^{d+1}\theta_i+(d+r+1)u^d\,du\,\alpha_i .
\]
The extra term cancels in \eqref{eq:omega}. This also gives regularity
at points where the coordinate support drops or the image meets $Z$,
since the formula uses no division.

Over the function field, trivialize the differentials. For fixed $i$
the rows \eqref{eq:omega} span the same plane as $\alpha_i,\theta_i$.
Indeed the coefficient pairs $(-\theta_{ij},\alpha_{ij})$ span a
two-dimensional space by independence of the two rows. As $i$ varies
these planes span $w^\perp$. Choose $s$ generically independent rows
of \eqref{eq:omega} and take their signed maximal minors $(\Delta_j)_{j\in J}$.
This vector is nonzero generically and lies in the one-dimensional
kernel spanned by $w$. Thus
\[
                  x_k^r\Delta_j=x_j^r\Delta_k\qquad(j,k\in J)
\]
as global sections, since the identities hold generically. On the
open set $x_j\ne0$ take the quotient $\Delta_j/x_j^r$. These opens
cover $\PP^1$ and the quotients agree on their overlaps. We have
obtained a nonzero global section of
\begin{equation}\label{eq:negative}
      (\Omega^1_{\PP^1})^{\otimes s}\otimes H^{\,2(d+1)s-r}.
\end{equation}
Its degree is $-2s+(2(d+1)s-r)\deg H<0$, a contradiction.
The excluded incidences are empty geometrically for our chosen array,
so this argument applies after any extension of the ground field.

Finally each equation has degree $d+r+1$. By adjunction,
$\omega_X\simeq\OO_X(c(d+r+1)-N-1)$, which is very ample.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:criterion}]
Embed the union from Section~\ref{sec:union} in a larger projective
space if necessary to arrange $N\ge40$. This adds no tangent directions
to the union. Propositions~\ref{prop:bound} and~\ref{prop:ambient}
give one smooth ninefold $X$ over $\Q$ containing it. Any rational
chain on $X_F$ between marked points, after deleting constant links,
lies in $Z_F$. Conversely every chain on $Z_F$ lies on $X_F$.
Proposition~\ref{prop:union} proves \eqref{eq:criterion} and the
local conic assertion, and proper pushforward gives the equality in
$\CH_0(X)$. The points in \eqref{eq:points} are distinct and computable
by the rational group law and the fixed embedding. The point $Q$ lies
in a different coordinate block.

The Lefschetz theorems for smooth complete intersections give the
geometric Picard group and fundamental group asserted in the theorem
\cite[Expos\'es XII--XIII]{sga}. For every $n\ge1$, finite-coefficient
Lefschetz identifies $H^2_{\mathrm{\acute et}}(X_{\overline{\Q}},\mu_n)$
with the cyclic group generated by the hyperplane class modulo $n$.
The Kummer sequence gives $\Br(X_{\overline{\Q}})[n]=0$ for every $n$,
hence the geometric Brauer group vanishes. For a number field $K$,
Hochschild--Serre now embeds the quotient by constant classes into
$H^1(K,\Z)=0$, since the generator of the Picard group is defined over
$\Q$. Evaluation at $Q$ splits the constant map. See also
\cite[Cor.~4.4.5]{cts}. This proves the theorem and completes the
construction used in Section~\ref{sec:jump}.
\end{proof}

\end{document}